\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,needspace}
\usepackage{fancyhdr}
\usepackage{xcolor}
\definecolor{ink}{RGB}{25,52,83}
\definecolor{accent}{RGB}{0,117,110}
\definecolor{greyline}{RGB}{150,158,168}
\newcommand{\runningtitle}{Round complexity of orbit reconstruction}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Round Complexity of Orbit Reconstruction},
  pdfkeywords={Permutation groups, relational complexity, query complexity, adaptive reconstruction, partitions}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\lead}[1]{\par\smallskip\noindent{\bfseries #1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\newcommand{\FF}{\mathbb F}
\newcommand{\Ent}{\mathsf H}
\newcommand{\EE}{\mathbb E}
\begin{document}
\title{Round Complexity of Orbit Reconstruction}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Let a fixed finite group act on a finite alphabet. We seek to recover a
word of length $n$ up to one simultaneous relabeling. We know the
orbit of the letter at each position. A query returns the joint orbit
on $b$ labeled positions. For each fixed number of rounds we determine the
deterministic worst-case query count up to constant factors, uniformly
over feasible widths. The exponent depends on the largest relational
complexity left after successive choices of one reference letter per
active orbit and passage to their common stabilizer. For transitive
actions, we also give a finite criterion for a partition-crossing
condition to characterize sufficient families of queries.
For triples on four letters, allowing only even relabelings
asymptotically doubles the one-round cost, yet reduces the two-round
cost from order $n^{4/3}$ to order $n$. For all $n\ge121$ a
three-round deterministic strategy for even relabelings beats the
worst-case expected cost of every zero-error strategy for unrestricted
relabelings, regardless of its number of rounds.
\end{abstract}


\section{Local orbit queries}

Consider a word over four unnamed letters. A triple of positions
reveals which letters coincide. If only even
relabelings are allowed, a triple of distinct letters carries one
extra bit. This bit can make reconstruction harder when all triples
must be chosen in advance, yet easier as soon as a second round is
allowed. We ask how the group of permitted relabelings determines
the cost of feedback.

Let a finite group $G$ act on a finite nonempty alphabet $X$. The
unknown word is $x\in X^n$. The goal is to determine its orbit $Gx$
under the diagonal action. We know the list of individual orbits
$(Gx_i)_{i=1}^n$ before any queries. For a transitive action this
list provides no information. We take $n\ge b\ge1$ and write
$[n]=\{1,\ldots,n\}$. A query on $U\subseteq[n]$, $|U|=b$, returns $G(x|_U)$,
with the positions still labeled. We call $U$ a window. A reply may
be restricted to any subset of $U$, so shorter queries can be padded
to size $b$.

Each round consists of a batch chosen before any of its replies
are seen. For each given list minimize the worst-case number of
queries among deterministic strategies using at most $r$ rounds.
Let $Q_r(G,X;n,b)$ be the maximum of these minima over all lists.
Write $F=Q_1$ and let $Q$ denote the cost with no round limit. We count queries only,
with the action fixed. A trivial action costs zero, since the given
list determines the word.

\subsection{The parameter that changes with the number of rounds}
The relational complexity $\rho(G,X)$ is the least positive integer
$c$ such that two words of any common length are in the same orbit
whenever all restrictions to at most $c$ positions are in the same
orbit. In particular $\rho=1$ for the trivial action. Any action
moving a letter has $\rho\ge2$, by comparing $(u,u)$ with $(u,gu)$
for $gu\ne u$. For arity at least two the pair data determine the
equality partition. Retaining one position per distinct letter then
suffices to check alignment. In particular $\rho$ is computable by
testing lengths up to $|X|$.

Define a step from $(G,X)$ as follows. Choose a nonempty union $Y$
of $G$-orbits in $X$, and in each of these orbits choose one letter.
Let $a$ be the ordered list of chosen letters. Pass to
\[
             (G_{(a)},Y),\qquad
 G_{(a)}=\{g\in G:g a_i=a_i\ \text{for every }i\}.
\]
The new alphabet includes the chosen letters. The subgroup acts
simultaneously on all included orbits. The choices in different
orbits need not be equivalent under $G$. Define
\begin{equation}\label{eq:tau}
 \tau_0(G,X)=\rho(G,X),\qquad
 \tau_r(G,X)=\max_{Y,a}\tau_{r-1}(G_{(a)},Y).
\end{equation}
For a transitive action, $\tau_1=\rho(G_u,X)$ for any $u\in X$.
Further steps may involve several orbits.

\begin{theorem}[Round complexity]\label{thm:main}
Suppose $G$ moves at least one letter. Fix an integer $r\ge1$.
Put
\[
 a_r=2-2^{1-r},\qquad
 p_r(t)=\frac{1}{1-2^{1-r}(1-1/t)} .
\]
Uniformly for $\rho(G,X)\le b\le n$, with $t=\tau_r(G,X)$,
\begin{equation}\label{eq:main}
 \boxed{\displaystyle
 Q_r(G,X;n,b)=\Theta_{G,X,r}\left(
       \max\left\{\frac nb,\left(\frac{n}{b^{a_r}}\right)^{p_r(t)}
       \right\}\right).}
\end{equation}
For $n\ge\rho(G,X)$ and $b<\rho(G,X)$ reconstruction is impossible
in the worst case, even with unrestricted feedback.
\end{theorem}

For a nontrivial action at fixed feasible width the exponent is $p_r(\tau_r)$.
For $r=1$ it is $\tau_1$. Each step from a nontrivial action either
discards all moved letters or passes to a proper subgroup. Thus
$\tau_r=1$ eventually, and the first such $r$ is exactly the least
number of rounds giving linear cost at fixed width. With unrestricted
rounds $Q=\Theta_{G,X}(n/b)$ uniformly in feasible $b$.

For variable widths one can read off the transition to this last
order directly. For $t=\tau_r>1$, division of the second term in
\eqref{eq:main} by $n/b$ gives $n^{p_r(t)-1}/b^{a_r p_r(t)-1}$.
Consequently
\begin{equation}\label{eq:width}
 Q_r=\Theta(n/b)\quad\Longleftrightarrow\quad
 b=\Omega\bigl(n^{(t-1)/(2^{r-1}t-1)}\bigr).
\end{equation}
When $t=1$ every feasible width gives this order.

\begin{center}
\small
\begin{tabular}{@{}lccccc@{}}
\toprule
Action & Minimum width & One round & Two rounds & Three rounds & Four rounds\\
\midrule
$S_4$ & 2 & 2 & $4/3$ & 1 & 1\\
$A_4$ & 3 & 2 & 1 & 1 & 1\\
$S_6$ & 2 & 2 & $4/3$ & $8/7$ & $16/15$\\
$A_6$ & 5 & 4 & $3/2$ & $8/7$ & 1\\
\bottomrule
\end{tabular}\par
\smallskip
\small Exponents of $n$ for the natural actions at fixed feasible width.
\end{center}

\subsection{Relation to earlier work}
Relational complexity is the arity invariant studied by Cherlin
\cite{cherlin} and by Gill, Lod\'a and Spiga \cite{gls}.
The natural symmetric and alternating examples are classical
\cite[Remark~2.5 and Example~2.6]{wiscons}. For $n\ge\rho$, arity determines the
smallest usable width. Our question concerns the number of windows
at a given width.

For $S_m$ in its natural action, a reply is exactly a strong subset
query in the partition learning model of Black, Mazumdar and Saha
\cite{bms}. Their results include the exponent $2^r/(2^r-1)$ in
the range $1\le r\le m-2$ and the corresponding dependence on
width. We use their ideas of learning blocks and leaving an
independent set for later rounds. For general actions, equality
data on a block do not determine how to align its letters with
those in other blocks. We keep the joint orbit of one reference
position per active orbit. This produces the same stabilizer action
in the upper and lower bounds. In particular, the terminal arity
in \eqref{eq:tau} can exceed two.

Chakrabarty, Dudeja and Saulpic \cite{cds} study randomized partition
learning with pair queries, including the distinction between two
and three rounds. Theorem~\ref{thm:main} concerns deterministic
strategies. Our randomized comparison uses triples, requires zero
error and places no round limit on the randomized competitor.

Section~\ref{sec:proof} proves the round bound. Section~\ref{sec:fam}
computes the parameters in examples. Section~\ref{sec:fixed}
asks when fixed designs are characterized by the classical
partition-crossing condition \cite{bt}. Section~\ref{sec:four}
compares the costs and information gained from triples on four letters.

\section{Proof of the round bound}\label{sec:proof}

Write $c=\rho(G,X)$, $s=|X|$ and $x=n/b$ in this section.
All implicit constants
may depend on the action and on $r$. There are finitely many actions
in the recursion, so constants for the smaller problems can be chosen
uniformly. We write $A\gtrsim B$ if $A\ge C B$ for a positive
constant with these dependencies.

\subsection{Anchors and width}

For $c\ge2$, minimality of $c$ provides two words of length exactly
$c$ in distinct orbits with matching orbits on every proper subset.
Indeed, take a pair agreeing through arity $c-1$ and restrict to
a distinguishing set of size $c$. Repeat the first letter of each
word at all remaining positions to reach any length $n\ge c$.
The individual orbit lists still agree, and every window of width
less than $c$ sees only a proper subset of the original indices.
This proves the impossibility assertion. Henceforth $b\ge c$.

We will also use a general lower bound. Prescribe the same nonsingleton
orbit at all positions and follow the replies from a constant word.
An unqueried position can be changed without affecting the transcript,
and the change destroys constancy. Thus even an unrestricted algorithm
needs at least $x$ queries in the worst case.

\begin{lemma}[Reading relative to anchors]\label{lem:anchors}
Let $Y$ be the union of the orbits present in the list. Choose one
position, called an anchor, from each such orbit. Choose a
representative $a$ of the joint anchor orbit and put $H=G_{(a)}$. Then
$\rho(H,Y)\le c$. After normalizing the anchors to $a$, a query
for the $H$-orbit on any set of at most $b$ nonanchor positions can be
implemented by $O_{G,X}(1)$ simultaneous $G$-queries of width $b$.
The queried sets can be specified without knowing $a$.
\end{lemma}
\begin{proof}
For two words on $Y$ agreeing through arity $c$ under $H$, prepend
$a$ to both. The augmented words agree through arity $c$ under $G$.
A global alignment fixes $a$, proving the inequality.

For the simulation, adjoin the anchor positions to the requested set.
Any representative of its joint $G$-orbit can be aligned with $a$.
All such alignments give precisely one $H$-orbit on the other
positions. To read the augmented set, split its at most $b+s$
positions into groups of size at most $\lfloor b/c\rfloor$.
There are at most $1+2c(b+s)/b$ groups. Read the unions of at most
$c$ groups, padding when necessary. This gives all restrictions
through arity $c$, hence the joint orbit. The grouping and padding
use only position labels.
\end{proof}

In particular we can learn the anchor orbit and all individual
$H$-orbits in a single round of $O(x)$ queries by grouping the
nonanchors into batches of size at most $b$. If no other positions
remain, read the anchors alone by the same construction.

\subsection{One round}

We first prove $F=\Theta(x^{\tau_1})$. In the upper bound, select
anchors from the given list and set $t=\tau_1(G,X)$. Split the
remaining positions into groups of size at most $\lfloor b/t\rfloor$,
which is positive by Lemma~\ref{lem:anchors}. There are $O(x)$ groups.
For every union of at most $t$ groups, read the joint orbit with the
anchors as in the lemma. Include the empty union to learn the anchor
orbit itself. This takes $O(x^t)$ queries in one round. Whatever
the actual anchor values, the resulting action has complexity at
most $t$, so the relative readings recover the entire orbit.

If $t=1$, the general lower bound suffices. Otherwise take $Y,a$
attaining the maximum in \eqref{eq:tau} and let $H=G_{(a)}$.
Choose two $t$-letter words $u,v$ on $Y$ in different $H$-orbits
that agree on all proper restrictions under $H$. In particular,
$u_i$ and $v_i$ belong to the same parent orbit for each $i$.

Reserve one position for each letter of $a$. Split the remaining
positions nearly equally into $t$ blocks, giving block $i$ the
parent orbit of $u_i$. These are separate blocks even when some
orbits coincide. For each choice of one position from each block,
place $u$ or $v$ at the chosen positions. Fill every other position
with its orbit's anchor letter. Any global alignment must fix the
anchors, so these two words have different targets. Every window
missing a chosen position has the same reply on both words. The
list of individual orbits is independent of the choice. Hence a
fixed design must contain every such transversal in some window.
For $n\ge 2(s+t)$ there are $\Omega(n^t)$ transversals, and a window
contains at most $b^t$. Bounded $n$ is covered by the bound $x$.

\subsection{The cost of one fewer round}

The first batch will leave a smaller problem for the anchor
stabilizer. In the upper bound we compress each block of positions
to a bounded number of representatives. In the lower bound we find
enough positions that the first batch cannot compare with one another.
The two estimates match when the first batch and the residual
problem have comparable costs.

For $r\ge2$ put $t=\tau_r(G,X)$, $p=p_{r-1}(t)$ and $a'=a_{r-1}$.
For both bounds we use the same target cost $D$, given by
\begin{equation}\label{eq:balance}
 D_0=\left(\frac{x^2}{b^{a'}}\right)^{p/(p+1)}
     =\left(\frac{n}{b^{a_r}}\right)^{p_r(t)},\qquad
 D=\max\{x,D_0\}.
\end{equation}
Indeed $a_r=1+a'/2$ and $p_r(t)=2p/(p+1)$. Since $x\ge1$,
we have $x\le D\le x^2$.

\lead{Upper bound}
Assume the theorem for $r-1$ rounds. Use
$M=\lceil x^2/D\rceil$ blocks of nearly equal sizes on the
nonanchor positions, allowing empty blocks. In the first round
obtain the anchor orbit and the individual orbits under its
stabilizer as in Lemma~\ref{lem:anchors}. In parallel, learn the
equality partition within each block. To do so, split the block
into pieces of size at most $\lfloor b/2\rfloor$ and query every
piece and every union of two pieces. The total first-round cost is
\[
 O\bigl(x+M(1+x/M)^2\bigr)=O(D),
\]
since $M\le 2x$ and $x^2/M\le D$.

Retain one position per equality class in each block. There are
$m\le sM$ retained positions and their individual $H$-orbits are
known. Recovering the $H$-orbit of these representatives determines
the full word up to $G$ by copying within each class and restoring
the anchors. If $m=0$ or $H$ acts trivially on $Y$, we are done.
For $0<m<b$, apply Lemma~\ref{lem:anchors} once to the whole list,
padding in the original word. This takes $O(1)$ queries in one
additional round. In the remaining case $m\ge b\ge c\ge\rho(H,Y)$.
Apply induction to $(H,Y)$ with width $b$ and simulate each of its
queries by Lemma~\ref{lem:anchors} in the same round. In all cases
the additional cost is
\[
 O\left(1+\frac mb+\left(\frac{m}{b^{a'}}\right)^p\right)=O(D).
\]
Here $\tau_{r-1}(H,Y)\le t$ and $p_{r-1}$ is increasing. The
extra $1$ handles bases below one. The last estimate uses
$m=O(x^2/D)$ and $D^{p+1}\ge(x^2/b^{a'})^p$.

\Needspace{10\baselineskip}
\lead{An independent set with prescribed types}
For the lower bound, let $q=Q_r(G,X;n,b)\ge x$. We need
the following elementary form of the independent set argument.

\begin{lemma}\label{lem:pools}
Let $q\ge x=n/b$. Suppose disjoint sets of positions each have size at least
$\delta n$, with $0<\delta\le1$. Given at most $q$ windows, one
can retain
\[
                     k=\left\lfloor\frac{\delta^2 x^2}{4q}\right\rfloor
\]
positions in each set so that every window meets the union of the
retained positions at most once.
\end{lemma}
\begin{proof}
Join two positions if a window contains both. There are at most
$qb^2/2$ edges. For $k\ge1$, sample $2k$ positions uniformly
without replacement from each set, independently across sets.
This is possible since $2k\le\delta^2 x/2\le\delta n$. The inclusion
probability for both ends of any edge is at most $(2k/(\delta n))^2$,
also within a single set by sampling without replacement. Thus the
expected number of sampled edges is at most
\[
 \frac{qb^2}{2}\left(\frac{2k}{\delta n}\right)^2
       =\frac{2qk^2}{\delta^2 x^2}\le\frac k2 .
\]
For a choice with at most $k/2$ edges delete an endpoint of each
edge, then trim each set to $k$ positions.
\end{proof}

\lead{Lower bound}
When $t=1$, $D=x$ and we are done. Otherwise choose $Y,a$ attaining
\eqref{eq:tau}, so $H=G_{(a)}$ satisfies $\tau_{r-1}(H,Y)=t$. Use a list balanced over exactly the parent
orbits in $Y$. Reserve one position per orbit for its anchor.
For $n\ge4s$ the remaining sets have size at least $n/(2s)$ each.
Apply Lemma~\ref{lem:pools} with $\delta=1/(2s)$ to the first
batch of an optimal strategy for this list. The batch depends only
on the parent list. Bounded $n$ again needs no further argument.

If $k<b$, then $x^2=O(qb)$. As $a'\ge1$ and $q\ge1$,
\eqref{eq:balance} gives $D_0=O(q)$. Otherwise take a hardest
list of $k$ individual orbits for the action $(H,Y)$ with width
$b$ and $r-1$ rounds. Place its positions in the retained sets,
each in its prescribed parent orbit. This is possible even if all
$k$ positions use the same parent orbit. Fill every other position,
including the reserved ones, with its anchor letter.

This order of choices is important. The parent list fixes the first
batch before we select the variable positions. The smaller list
then determines every reply in that batch.
A window contains at most one variable position, and the $H$-orbit
of its letter is given. All fillers are fixed by $H$.
In each later round a parent query can be answered by at most one
$H$-query on its variable positions, padded within the smaller word.
Adjoining the fixed fillers to a representative determines the
parent reply. Finally, two embedded words agree up to $G$ only if
they agree up to $H$ on the variable positions, by the reserved
anchors. Thus the parent strategy solves the smaller problem in
$r-1$ rounds after simulation of its first batch without queries.

Since $t>1$, $H$ moves a letter on $Y$. Induction gives
\[
 q\ \ge\ Q_{r-1}(H,Y;k,b)
 \ \gtrsim\ \left(\frac{k}{b^{a'}}\right)^p
 \ \gtrsim\ \left(\frac{x^2}{qb^{a'}}\right)^p .
\]
The last comparison uses $k\ge b\ge2$ to absorb the floor.
Rearranging yields $q\gtrsim D_0$, completing the proof of
Theorem~\ref{thm:main}.

\section{Computing the exponents}\label{sec:fam}

\subsection{A single orbit}
Assume $G$ is transitive on $X$ and $|X|\ge2$. Write
$c=\rho(G,X)$ and $t=\rho(G_u,X)$ for any $u\in X$. Then
\begin{equation}\label{eq:ct}
                           t\le c\le t+1 .
\end{equation}
The first inequality follows from Lemma~\ref{lem:anchors}.
For the second, move the first letter of each of two words to $u$.
Agreement on windows containing the first position and at most
$t$ others gives agreement through arity $t$ under $G_u$ on the
remaining positions. One element of $G_u$ aligns them all.
Consequently, for $c\le b\le n$ the gain $F/Q$ is of order
$(n/b)^{t-1}$. We assume this range in the cost comparisons below.

\Needspace{7\baselineskip}
The case $t=1$ occurs precisely when the faithful image of $G$ acts
regularly, that is, transitively with trivial point stabilizers.
In this case
\[
                   F=Q=\left\lceil\frac{n-1}{b-1}\right\rceil .
\]
Indeed the hypergraph of queried windows must be connected at every
leaf. Otherwise the letters in one component can be moved together
to change equality across components. Each query reduces the component
count by at most $b-1$. Conversely the unique group elements in the
faithful image aligning two words on overlapping windows agree at a
shared position and hence coincide. Windows sharing one anchor and
adding up to $b-1$ fresh positions attain the bound.

\subsection{Symmetric and alternating groups}
For the natural actions on $m$ letters, the successive values are
\begin{align}
 \tau_r(S_m)&=\begin{cases}2&r\le m-2,\\1&r\ge m-1,\end{cases}
                       &&(m\ge2),\label{eq:sym}\\
 \tau_r(A_m)&=\max\{1,m-r-1\} &&(m\ge3).\label{eq:alt}
\end{align}
These formulas include $r=0$. The symmetric orbit is exactly the
equality partition. For $A_m$, a partial relabeling involving at
most $m-2$ letters can be made even by swapping two unused images.
On $m-1$ distinct letters the last image is forced, so parity is
detectable. Thus two words related by an odd permutation on
$m-1$ distinct letters witness the lower bound on arity.
Conversely, once equality is known, a single restriction using
$m-1$ letters decides parity whenever that many occur. After each
step there is at most one nonsingleton orbit, with the same type
of group on one fewer letter if the moving orbit was included.
Keeping it whenever possible maximizes the final complexity.
This proves \eqref{eq:sym}--\eqref{eq:alt}.

In particular, for fixed $m\ge3$ and $1\le r\le m-2$ the symmetric
case gives
\[
     \Theta_{m,r}\left(\max\{n/b,\ n^{2^r/(2^r-1)}/b^2\}\right).
\]
This agrees with the strong subset bound of Black, Mazumdar and
Saha \cite[Theorem~1.6 of the arXiv version]{bms} in the indicated
range. The pair-query lower bound used there assumes $r\le m-2$
\cite[Section~2.2, p.~9]{bms}. It transfers to strong queries because
one window can be simulated by its $\binom b2$ pairs in the same
round. The restriction matters for fixed $m$. For $r\ge m-1$ the
cost is $\Theta_m(n/b)$. In each round compare one unclassified
representative with the others in groups of at most $b-1$ and remove
its entire class. After $m-1$ such rounds the remainder, if any,
is one class.

For $A_m$, the minimum number of rounds giving linear cost at fixed
width $b\ge m-1$ is $m-2$. For example $A_6$ gives two-round cost
$\Theta(\max\{n/b,n^{3/2}/b^{9/4}\})$ for $5\le b\le n$.
Thus $b=\Omega(n^{2/5})$ is necessary and sufficient to reach
order $n/b$ in two rounds.

\subsection{What the individual orbits tell us}
Let $C_2$ interchange $0,1$ and fix $*$. With the given list one
knows all occurrences of $*$. Comparing a single remaining position
with the others in batches of at most $b-1$ recovers the binary
subword up to a flip. If fewer than two remain there is nothing
to query. The total is $O(n/b)$ queries in one round for $b\ge2$.

If the list is withheld, a fixed family must cover every pair. For a
missed pair, put $(0,0)$ or $(0,1)$ there and $*$ everywhere else.
No window distinguishes the words. Conversely all pair orbits
reveal the stars and the equality partition of the remaining letters.
Thus at fixed width $b\ge2$ withholding the list changes the
one-round order from $n$ to $n^2$.

The two choices in \eqref{eq:tau} matter separately. Let $S_3$ act
on two copies of its natural three-letter set and one copy of its
regular action. Including the regular orbit forces a trivial
stabilizer. With only the two natural orbits, two anchors with the
same underlying label leave a common transposition, while different
labels leave the identity. The common transposition has complexity
two, since the orbit of a pair records whether the two moving
letters require the same flip. Thus neither taking $Y=X$ throughout
nor normalizing the anchors independently is valid.
\subsection{Why several orbits must be retained together}
Fix $k\ge2$ disjoint triples of letters. Let $G$ consist of
independent permutations of the triples subject to the constraint
that the product of their signs is $+1$. On any one triple the
induced action is $S_3$, but
\[
                    \rho(G,X)=2k,\qquad \tau_1=k,\qquad \tau_2=1 .
\]
Indeed each local permutation has prescribed parity only when at
least two distinct letters of its triple are used. Pair data give
the individual equality partitions. If all signs are forced, two
positions per triple suffice to test the product. Using exactly
two different letters per triple and reversing one pair shows
necessity, since omitting any position frees a sign.

Choosing one anchor per triple leaves the group of even numbers
of flips on the $k$ remaining pairs. Its complexity is $k$.
The equality pattern on each pair and a single representative
of each used pair decide whether the flips align the words, and a
word using one letter from every pair exhibits the parity obstruction.
In the next step every included pair is fixed pointwise by its
chosen letter's stabilizer. If the first step instead uses a proper
subcollection of triples, its induced stabilizer has independent
flips, of complexity at most two, and again the next action is
trivial. Thus the one-round exponent can grow arbitrarily large
even though each individual orbit has size three.

\section{When does crossing every partition suffice?}\label{sec:fixed}

Keep a transitive action of degree at least two, with $c,t$ as in
\eqref{eq:ct}. Call a family of windows sufficient if its replies
determine the orbit of every word. We ask for its exact combinatorial
description. Throughout this section $n\ge b\ge c$.

\subsection{Two necessary conditions}
A family \emph{covers} a set if a single window contains the set.
A sufficient family must cover every $t$-set of positions. For $n>t$
put a minimal pair of $G_u$-witnesses on that set and fill the other
positions with $u$, as in the one-round proof. For $t=1$ use two
distinct singleton $G_u$-orbits. When $n=t$ we must have $b=n=c$
and a query is necessary. If $c=t$, coverage also suffices, by the
definition of arity. Thus with $C(n,b,t)$ denoting the usual covering
number,
\[
 \begin{array}{ll}
 F=C(n,b,t) & (c=t),\\
 C(n,b,t)\le F\le C(n-1,b-1,t) & (c=t+1).
 \end{array}
\]
The second upper bound keeps one anchor in every window.

A window \emph{crosses} a partition into $c$ nonempty classes if
it meets every class. Every sufficient family crosses every such
partition. Indeed take minimal $c$-letter witnesses for $G$ and
repeat their $i$-th entries throughout class $i$. Only a crossing
window distinguishes the words. When $c=t+1$, crossing implies
coverage of all $t$-sets, by taking $t$ singleton classes.

Two boundary cases can be decided immediately. If $c=2$ and $t=1$,
crossing all bipartitions means connectivity, which suffices by
Section~\ref{sec:fam}. If $c=t$, crossing alone fails as a universal
criterion at every $b\ge c$. On $n=b+1$ positions fix a $c$-set $A$
and query $[n]\setminus\{i\}$ for $i\in A$. No window covers $A$.
Yet in each $c$-partition some $i\in A$ lies in a nonsingleton
class, and its window crosses the partition.

\Needspace{14\baselineskip}
Call a partial map \emph{extendible} if it is the restriction of
one element of $G$. A transversal selects one point from each class.

\begin{theorem}[Finite test for crossing]\label{thm:cross}
Let $c=t+1\ge3$. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At some fixed width $b\ge c$, crossing every $c$-partition
suffices for all lengths $n\ge b$ and all window families.
\item The same is true at every width $b\ge c$.
\item For each nonextendible injection $f:D\to X$, $D\subseteq X$,
whose restrictions to fewer than $c$ letters are all extendible,
there is a partition of $D$ into $c$ nonempty classes such that
$f$ is nonextendible on every transversal.
\end{enumerate}
The extending element in the local hypothesis may depend on the subset.
If the test fails, it already fails at width $c$ and length at most
$|X|$.
\end{theorem}

\begin{proof}
Suppose (iii) holds and the windows cross every $c$-partition.
Every set of at most $c-1$ positions is covered, so two words
giving the same replies have the same equalities and induce an
injection $f$ between their sets of used letters. Every restriction
of $f$ to fewer than $c$ letters extends to a group element.
If $f$ does not extend, pull the partition from (iii) back to the
positions of the first word. A crossing window contains a transversal
and distinguishes the words. This proves (ii), which implies (i).

Conversely, suppose (iii) fails. For each letter of $D$ use a block
of $b$ copies, and compare the word so obtained with its image under
$f$. Take all $b$-windows on which the two orbit replies agree.
Color the positions with $c$ colors, using each color. If some
block is multicolored, choose two colors there and one representative
of each remaining color anywhere. These $c$ positions use fewer
than $c$ blocks. Pad within the same blocks to get an agreeing
window. Otherwise the coloring partitions $D$, and failure of (iii)
gives an extendible transversal. Pad using its blocks. Every
partition is crossed, although the full orbits differ. At width $c$
one copy of each letter suffices, by the monochromatic-block case.
\end{proof}

For $A_m$, $m\ge4$, the test holds. Here $c=m-1$ and a
nonextendible injection uses $m-1$ or $m$ letters. Its unique
completion is odd. Use singleton classes in the former case and
merge two letters in the latter. Every transversal determines the
same odd permutation. Hence
\begin{equation}\label{eq:crosscost}
                   F(A_m;n,b)=f(n,m-1,b),
\end{equation}
where $f(n,k,b)$ is the minimum number of $b$-sets crossing every
$k$-partition \cite{bt}. In particular, the known diagonal estimate
of Bujt\'as and Tuza \cite{btfirst,bt} gives, for fixed $k=m-1$,
\[
             F(A_m;n,k)=(1+o(1))\,\frac{2}{k}\binom{n-2}{k-1}.
\]

\subsection{Two actions of degree ten}

We next show that the arities alone do not characterize the sufficient
families. Both examples have $c=3$ and $t=2$.

\lead{An affine example}
On $\FF_5\times\FF_2$ let the group consist of
\[
                 (u,v)\longmapsto(\alpha u+\beta,v+\gamma),
 \qquad \alpha\in\FF_5^\times,\quad\beta\in\FF_5,\quad\gamma\in\FF_2 .
\]
The stabilizer of $(0,0)$ acts by a common scalar on the first
coordinate, so pairs determine its orbits, and it moves a point.
For the full action, the triples with first coordinates $(0,1,2)$
and $(0,1,3)$ and second coordinates all zero agree on pairs but
not globally. This proves the arities by \eqref{eq:ct}.

A family crossing every three-partition reads every pair. For two
words with equal replies, this fixes the common second-coordinate
shift and gives a partial injection on first coordinates. If that
injection is not affine, its graph in $\FF_5^2$ is noncollinear.
Choose a line through two graph points. Partition the graph into
one of those points, the other points on that line, and the points
off the line. Every transversal is noncollinear, contradicting a
crossing reply. Thus crossing suffices.

\lead{A signed triple system}
Use $X=\FF_3^2\cup\{\infty\}$ and write $N(u)=u_1^2+u_2^2$ over
$\FF_3$. For distinct points define
\[
 e(u,v)=N(u-v)\quad(u,v\ne\infty),\qquad e(\infty,v)=e(v,\infty)=1.
\]
The values are $\pm1$. Give a triple of distinct points the sign
$e(u,v)e(v,w)e(w,u)$ and let $G$ consist of all permutations
preserving these signs. This is the ten-point projective-line
example among finite homogeneous triple systems \cite{lt}. Indeed
on $\FF_9=\FF_3[i]$, $i^2=-1$, we have $N(u)=u^4$, the quadratic
character for $u\ne0$. We give the details needed here.

Translations fix infinity and preserve signs. So does the involution
interchanging $0,\infty$ and sending $u\ne0,\infty$ to $u/N(u)$.
Indeed for finite nonzero distinct $u,v$ the new edge value is
$N(u-v)/(N(u)N(v))$. On all pairs the change is multiplication
by $d(u)d(v)$, where $d(0)=d(\infty)=1$ and $d(u)=N(u)$ otherwise.
These factors cancel on triples. This proves transitivity.

The stabilizer of infinity is exactly the automorphism group of the
$3\times3$ rook graph. Two different cells are adjacent when they
agree in a coordinate, precisely when their edge sign is positive.
Triples with infinity recover these signs, which in turn determine
all triple signs.

To see that the stabilizer has complexity two, regard the cells as
edges of $K_{3,3}$. A bijection of used cells preserving adjacency
and nonadjacency preserves edge incidence. In any selected edge
set the maximal cliques of incident edges of size at least two
are precisely the stars at vertices of degree at least two, since
the graph is bipartite. They recover those vertices, and missing
endpoints of edges can be added as leaves. On each component with at least
two edges the induced vertex map either preserves the sides or
interchanges them. There are at most two such components. If there are two, each is a two-edge
star and their centers lie on opposite sides, in both source and
image. Thus one global choice of whether to swap sides works on
all components. Isolated edges can be matched with either orientation.
Extend the resulting partial permutations of the two sides to full
permutations. This proves $t=2$.

Row and column permutations and transposition act transitively on
cells. Hence $G$ is doubly transitive. Both signs occur, so $c\ge3$ and \eqref{eq:ct} gives $c=3$.
Moreover two ordered triples of distinct letters agree up to $G$
exactly when their signs agree. Move the first letter to infinity
and use the rook graph on the other two.

For a family of triples on five positions let $R$ be the graph on
those positions whose edges are the complements of the \emph{unqueried}
triples. Thus adding a query deletes an edge of $R$.

\begin{proposition}\label{prop:ten}
At length five and width three the affine action admits precisely
the families for which $R$ is a forest or a five-cycle. The signed
triple action admits precisely the forests. The numbers of sufficient
families are respectively $303$ and $291$, and their minimum sizes
are five and six.
\end{proposition}
\begin{proof}
The crossing condition here is the five-vertex case of the graph
reduction for partitions into $n-2$ classes \cite{ster,bt}.
A missed partition of type $3+1+1$ corresponds exactly to a triangle
in $R$ on the three-element class. For type $2+2+1$ it corresponds
to a four-cycle between the two pairs. Thus crossing holds exactly
when $R$ is a forest or a five-cycle. This settles the affine case
and is necessary for the signed case.

For the signed action set $e(u,u)=1$, so triples with repetitions
have positive sign. On any four positions the product of the four
triple signs is $+1$, since every edge occurs twice. This is the
two-graph parity identity \cite{seidel}. Suppose $R$ is a forest and
two words agree on all queried orbits. Crossing gives equality
information on every pair. Form a subgraph of $R$ from complements
of triples whose signs differ. The degree at a position counts
differences on the other four positions and is therefore even.
Any forest with an edge has a vertex of degree one. Hence
the subgraph has no edges, and all triple orbits agree. Since $c=3$,
the words are equivalent.

\Needspace{12\baselineskip}
To exclude the five-cycle, index positions by $0,\ldots,4$ and
write $ij$ for a cell $(i,j)$. Compare the words
\[
 (\infty,00,01,02,11),\qquad(\infty,00,11,02,12).
\]
Direct multiplication gives
\begin{center}
\begin{tabular}{@{}lccccc@{}}
\toprule
Equal replies & 013 & 014 & 024 & 123 & 234\\
Different replies & 012 & 023 & 034 & 124 & 134\\
\bottomrule
\end{tabular}
\end{center}
Querying the top row leaves the cycle $0,2,1,4,3,0$ in $R$.
The bottom row proves that the words lie in different orbits.
Relabeling the positions excludes every five-cycle.

The forest counts for zero through four edges are
$1,10,45,\binom{10}{3}-10=110$ and
$\binom{10}{4}-10\cdot7-15=125$.
Indeed a four-edge set with a cycle contains either a triangle
with one extra edge or a four-cycle. This gives $291$ forests
and there are $4!/2=12$ five-cycles. The family size is $10-|E(R)|$,
which gives the two optima.
\end{proof}

\Needspace{17\baselineskip}
\section{A reversal on four letters}\label{sec:four}

Allowing only even relabelings refines both the target and the
replies. At width three write $F_G(n)$ for the one-round cost,
$Q_{r,G}(n)$ for the cost in at most $r$ rounds and $Q_G(n)$ for
unrestricted deterministic cost.

\begin{theorem}\label{thm:reverse}
For every $n\ge5$,
\[
             F_{A_4}(n)>F_{S_4}(n),\qquad Q_{A_4}(n)<Q_{S_4}(n).
\]
The fixed cost ratio $F_{A_4}/F_{S_4}$ tends to two. The respective
two-round costs have orders $n$ and $n^{4/3}$. Moreover,
\begin{align}
 Q_{3,A_4}(n)&\le \lfloor n/2\rfloor+\lfloor n/4\rfloor+
                  \lfloor n/8\rfloor+1,\label{eq:fourupper}\\
 Q_{S_4}(n)&\ge (\log_5\sqrt{30})\,n-O(1).\label{eq:fourlower}
\end{align}
For independent uniform letters and any zero-error randomized
$S_4$ strategy with query count $T$ and no round limit,
\begin{equation}\label{eq:avg}
           \EE T>\tfrac9{10}(n-1)-\tfrac98 .
\end{equation}
Thus for $n\ge121$ the deterministic three-round $A_4$ strategy
costs less in the worst case than any such $S_4$ strategy costs
in worst-case expectation.
\end{theorem}

\subsection{Exact fixed costs and adaptive upper bounds}

For $S_4$ it suffices and is necessary to cover every pair.
For $A_4$ use \eqref{eq:crosscost}. The covering theorem of Fort and
Hedlund \cite{fh} and the three-partition result \cite{diao,bt}
therefore give, for $n\ge3$,
\begin{equation}\label{eq:fixedfour}
 F_{S_4}(n)=\left\lceil\frac{n\lfloor n/2\rfloor}{3}\right\rceil,
 \qquad F_{A_4}(n)=\left\lceil\frac{n(n-2)}3\right\rceil .
\end{equation}
The arguments of the ceilings differ by at least $n(n-4)/6\ge2$
for $n\ge6$. At $n=5$ the costs are four and five. The leading
terms are $n^2/6$ and $n^2/3$, giving the limiting factor of two.
The two-round orders follow from \eqref{eq:sym}--\eqref{eq:alt}.

For $A_4$ two distinct letters determine a relabeling uniquely.
After one triple, keep two distinct representatives if possible,
and otherwise one. A query containing these representatives and
one new position can be aligned with all positions already read.
When only one letter has occurred, this alignment is unique up
to its stabilizer, which fixes every old position. Padding and
discarding extra data gives $Q_{A_4}(n)\le n-2$.

\Needspace{6\baselineskip}
For the stronger bound \eqref{eq:fourupper}, choose an anchor
position $a$ and query it with consecutive pairs of other positions,
using at most $\lfloor n/2\rfloor$ triples. Pad a final singleton
when needed. From each pair retain only one position with letter
different from the anchor, if one exists. Once the anchor and
the retained letter are known, both original letters can be
recovered by the unique alignment. If neither differs, copy the
anchor letter.

If the retained list is nonempty, repeat with an anchor $d$ among its positions.
The first retained list avoids the letter at $a$, and the second
avoids those at both $a$ and $d$. These two stages take at most
$\lfloor n/2\rfloor+\lfloor n/4\rfloor$ queries. The second list
has length $\ell\le\lfloor n/4\rfloor$ on at most two letters.
If $\ell>0$, read $(a,d,c)$ with one position $c$ from this list.
Query $c$ with pairs from the rest of this second list, padding a
final singleton if needed, to decide equality to its letter. Each unequal position must carry the fourth letter.
All these last queries can be chosen together, since only the
position of $c$ is needed. This third round costs at most $1+\lfloor\ell/2\rfloor$ queries. If $\ell=0$,
the two anchors, when both used, already have a unique joint orbit
of distinct letters. Undo both stages in reverse order.
This proves \eqref{eq:fourupper} and in particular gives the upper
bound $7n/8+1$.

\Needspace{12\baselineskip}
\subsection{Counting information when a query joins components}

An $S_4$ strategy must handle the subproblem with exactly four
classes. For $n>4$ this subproblem requires at least $3n-6$ pair
queries by Liu and Mukherjee \cite[Theorem~1.2]{lm}. Simulating
each triple by three pairs therefore gives $Q_{S_4}(n)\ge n-2$.
For the full problem with at most four classes, the loss of
information at mergers gives a stronger bound.

Here $G$ acts transitively on $s\ge2$ letters, the width is $b\ge2$,
and $B=|X^b/G|$. All logarithms in this subsection are to base two.
Use the uniform distribution on labeled words. At a node of a
deterministic decision tree, form the hypergraph of earlier windows,
including unqueried positions as isolated vertices. The compatible
words form a Cartesian product over its connected components.
Indeed, replaying the recorded replies forces exactly the same
query choices. Each component distribution is invariant under $G$.

Suppose a query meets $l$ components in positive sizes
$b_1,\ldots,b_l$. Let $\sigma=(\sigma_1,\ldots,\sigma_l)$ run through
tuples of local orbits on these parts. Given this tuple, the restrictions are independent
and uniform within their orbits. The conditional reply law on the
joint orbits $O$ projecting to $\sigma$ is therefore
\[
        p_\sigma(O)=\frac{|O|}{\prod_i|\sigma_i|}.
\]
Write $\Ent_1(p)=-\sum p_i\log p_i$ and
$\Ent_\infty(p)=-\log\max_i p_i$. For $j=1,\infty$ put
\[
 M_j(b_1,\ldots,b_l)=\sum_\sigma 2^{\Ent_j(p_\sigma)},\qquad
 \delta_j=\min_{\substack{l\ge2,\ b_i\ge1\\\sum b_i=b}}
       \frac{\log B-\log M_j(b_1,\ldots,b_l)}{l-1}.
\]
The sum includes tuples excluded by the history, for which we
still define $p_\sigma$ by the orbit sizes. Each term is at most
the support size of $p_\sigma$. The supports partition the $B$ possible
replies, so $M_j\le B$.

\begin{lemma}\label{lem:info}
For every correct deterministic tree with query count $T$,
\[
 (\log B)\max T \ge n\log s-\log |G|+(n-1)\delta_\infty,\qquad
 (\log B)\EE T \ge n\log s-\log |G|+(n-1)\delta_1 .
\]
\end{lemma}
\begin{proof}
If the largest branch has probability $z$, the mass of each tuple
$\sigma$ is at most $z/\max_O p_\sigma(O)$. Summing gives
$z\ge 1/M_\infty$. For entropy, the reply determines $\sigma$.
With $w_\sigma$ its mass, the chain rule and concavity of the logarithm give
\[
 \Ent_1(\mathrm{reply})=\sum_{w_\sigma>0}w_\sigma
        \log\frac{2^{\Ent_1(p_\sigma)}}{w_\sigma}\le\log M_1 .
\]
For a query confined to one component use the bound $\log B$.

At a correct leaf the hypergraph is connected. Otherwise pick a
position in each of two components. By transitivity one can relabel
the first component to switch between equality and inequality at
that pair, preserving all replies.
Hence the sum of $l-1$ along each path is $n-1$. Following a largest
branch retains at least $s^n 2^{(n-1)\delta_\infty} B^{-T}$ words
at the leaf, and at most $|G|$ are possible. This proves the first
claim. The transcript determines the orbit, of entropy at least
$n\log s-\log|G|$ since each orbit has at most $|G|$ words.
Summing the conditional reply entropies with each node weighted
by its probability of being reached gives transcript entropy at
most $(\log B)\EE T-(n-1)\delta_1$. This proves the second claim.
\end{proof}

\subsection{The five possible equality patterns}

For $S_4$, $b=3$, we have $B=5$. Three different components give
the law $(1,3,3,3,6)/16$, listing all equal, the three pair types,
and all distinct. With two components the two positions from one
component are either equal or distinct. The conditional laws are
$(1,3)/4$ and $(1,1,2)/4$, respectively. Thus a largest branch
retains at least $3/8$ for three components and $3/10$ for two.

Let $u,v$ count these two types of mergers along the largest-branch
path of length $T$. We have $2u+v=n-1$ and
\[
          5^T\ge\frac{4^n}{24}(15/8)^u(3/2)^v .
\]
Since $(3/2)^2>15/8$, the minimum occurs at $u=\lfloor(n-1)/2\rfloor$.
For $n=2h$ and $n=2h+1$ this gives respectively $30^{h-1}$ and
$5\cdot30^{h-1}$ as lower bounds on $5^T$. Equivalently,
\begin{equation}\label{eq:finite}
 Q_{S_4}(n)\ge n-2+
 \left\lceil(\lfloor n/2\rfloor-1)\log_5(6/5)\right\rceil .
\end{equation}
This proves \eqref{eq:fourlower} and gives at least $n-1$ for
$n\ge4$, proving the strict deterministic comparison.

For the average bound set $L=\log_2 5$. The two entropy bounds
$\log_2 M_1$ for three and two components are
\[
      H_3=\frac{29}{8}-\frac{15}{16}\log_2 3,\qquad
      H_2=\log_2\left(2\sqrt2+\frac{4}{3^{3/4}}\right).
\]
Here the smallest loss per merger is $(L-H_3)/2$. To see this,
$3^5<2^8$ gives $H_3>17/8$, so $2^{H_3}>17/4$ by $(17/16)^8<2$.
Since $2\sqrt2<17/6$ and $4/3^{3/4}<53/30$,
\[
 2^{2H_2}<(23/5)^2<85/4<5\cdot 2^{H_3}.
\]
Thus $L-H_2>(L-H_3)/2$. Lemma~\ref{lem:info} now yields
\[
 \EE T\ge \kappa(n-1)-\log_5 6,\qquad
 \kappa=\frac{2+(L-H_3)/2}{L}>\frac9{10}.
\]
Indeed $\kappa=\tfrac12+(6+15\log_2 3)/(32L)$, so the last
inequality is equivalent to $2^{30}3^{75}>5^{64}$.
Also $6^8<5^9$, proving \eqref{eq:avg} for deterministic trees.

A zero-error randomized strategy terminates and is correct almost
surely on each word. Since the input space is finite, almost every
fixed seed gives a correct deterministic tree on every input.
Averaging over the seeds preserves the bound. The worst expected
cost is at least the uniform average. For $n\ge121$ we have
$\tfrac9{10}(n-1)-\tfrac98\ge7n/8+1$, proving the final assertion
of Theorem~\ref{thm:reverse}. The cutoff is sufficient, with no
claim of minimality.

\medskip
\noindent\textbf{Finite checks.}
At width three, each entry lists $(F_G,Q_{2,G},Q_G)$. The program
in the source minimizes the size of a separating family for $F_G$
and tree depth for $Q_G$. For $Q_{2,G}$ it enumerates first batches up to
the choice of a first triple, then solves the fixed problem for each
reply vector.
\begin{center}
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
Action & $n=3$ & $n=4$ & $n=5$ & $n=6$\\
\midrule
$S_4$ & $(1,1,1)$ & $(3,3,3)$ & $(4,4,4)$ & $(6,6,5)$\\
$A_4$ & $(1,1,1)$ & $(3,2,2)$ & $(5,3,3)$ & $(8,4,4)$\\
\bottomrule
\end{tabular}
\end{center}
At $n=6$ five queries suffice for $S_4$ with unrestricted
feedback but fail with two rounds. A second check uses the $187$
partitions into at most four classes. For every first batch of size
one to four among the $20$ triples, some reply vector precludes
separation by the remaining queries in a budget of five.
This covers $\sum_{i=1}^4\binom{20}{i}=6195$ batches. One batch alone
is excluded by \eqref{eq:fixedfour}.

The program also checks the three-round $A_4$ strategy on all words
of lengths three through eight and the graph criterion in
Proposition~\ref{prop:ten} on all $2^{10}$ triple families. The general
bounds above do not depend on the computations.
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\begingroup
\small
\setlength{\bibsep}{3pt}

\endgroup


\begin{thebibliography}{99}

\bibitem{bms}
H. Black, A. Mazumdar and B. Saha,
\href{https://proceedings.mlr.press/v291/black25b.html}{Learning partitions
with optimal query and round complexities},
\emph{Proc. Mach. Learn. Res.} \textbf{291} (2025), 344--374.
\href{https://arxiv.org/abs/2505.05009}{arXiv:2505.05009}.

\bibitem{btfirst}
Cs. Bujt\'as and Zs. Tuza, Smallest set-transversals of $k$-partitions,
\emph{Graphs Combin.} \textbf{25} (2009), 807--816.
\doi{10.1007/s00373-010-0890-4}.

\bibitem{bt}
Cs. Bujt\'as and Zs. Tuza, Partition-crossing hypergraphs,
\emph{Acta Cybernet.} \textbf{23} (2018), 815--828.
\doi{10.14232/actacyb.23.3.2018.6}.

\bibitem{cds}
D. Chakrabarty, A. Dudeja and D. Saulpic,
Randomized algorithms for learning partitions with near optimal
query complexity in constant rounds, preprint (2026).
\href{https://arxiv.org/abs/2608.02176}{arXiv:2608.02176}.

\bibitem{cherlin}
G. Cherlin, On the relational complexity of a finite permutation group,
\emph{J. Algebraic Combin.} \textbf{43} (2016), 339--374.
\doi{10.1007/s10801-015-0636-8}.

\bibitem{diao}
K. Diao, G. Liu, D. Rautenbach and P. Zhao, A note on the least number
of edges of 3-uniform hypergraphs with upper chromatic number 2,
\emph{Discrete Math.} \textbf{306} (2006), 670--672.
\doi{10.1016/j.disc.2005.12.020}.

\bibitem{fh}
M. K. Fort, Jr. and G. A. Hedlund, Minimal coverings of pairs by
triples, \emph{Pacific J. Math.} \textbf{8} (1958), 709--719.
\doi{10.2140/pjm.1958.8.709}.

\bibitem{gls}
N. Gill, B. Lod\'a and P. Spiga, On the height and relational
complexity of a finite permutation group,
\emph{Nagoya Math. J.} \textbf{246} (2022), 372--411.
\doi{10.1017/nmj.2021.6}.

\bibitem{lt}
A. H. Lachlan and A. Tripp, Finite homogeneous 3-graphs,
\emph{Math. Logic Quart.} \textbf{41} (1995), 287--306.
\doi{10.1002/malq.19950410302}.

\bibitem{lm}
X. Liu and S. Mukherjee,
\href{https://proceedings.mlr.press/v178/liu22a.html}{Tight query
complexity bounds for learning graph partitions},
\emph{Proc. Mach. Learn. Res.} \textbf{178} (2022), 167--181.

\bibitem{seidel}
J. J. Seidel,
\href{https://research.tue.nl/en/publications/a-survey-of-two-graphs/}{A
survey of two-graphs}, in \emph{Atti Convegno Internazionale Teorie
Combinatorie}, Tomo I, Accademia Nazionale dei Lincei, Rome, 1976,
481--511.

\bibitem{ster}
F. Sterboul,
\href{https://www.sciencedirect.com/science/article/pii/0012365X75901065}{Un
probl\`eme extr\'emal pour les graphes et les hypergraphes},
\emph{Discrete Math.} \textbf{11} (1975), 71--78.

\bibitem{wiscons}
J. Wiscons, A reduction theorem for primitive binary permutation groups,
\emph{Bull. Lond. Math. Soc.} \textbf{48} (2016), 291--299.
\doi{10.1112/blms/bdw005}.
\end{thebibliography}
\end{document}